\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\D}{\mathcal{D}}
\newcommand{\shP}{\#\mathsf{P}}

\newcommand{\up}{\mathsf{up}}
\newcommand{\down}{\mathsf{down}}

\tikzset{
  tv/.style={circle,fill=black,inner sep=1.4pt},
  ret/.style={rectangle,draw=black,fill=white,minimum size=6pt,inner sep=0pt,thick},
  sret/.style={rectangle,draw=black,dashed,fill=white,minimum size=6pt,inner sep=0pt,thick},
  leaf/.style={inner sep=1pt,font=\small},
  arc/.style={-{Stealth[length=5pt]},thick},
  rarc/.style={-{Stealth[length=5pt]},thick,blue!60!black},
}

\title{Counting the distinct trees displayed by a tree-child network is $\#\mathsf{P}$-complete}
\newcommand{\PalomarID}{}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={},pdftitle={Counting distinct trees displayed by a tree-child network}}
\author{}
\date{}

\begin{document}
\makeatletter
\begin{center}
{\LARGE\@title\par}
\ifx\@author\@empty\else\medskip{\large\@author\par}\fi
\end{center}
\makeatother

\begin{abstract}
Semple and Wicke asked whether counting distinct displayed trees remains
$\shP$-complete for rooted binary tree-child networks. We prove that it does
under polynomial-time Turing reductions, even when the underlying graph is
triangle-free, every reticulation has a leaf child and all reticulations lie in one
biconnected component.

The reduction exploits the fact that two choices of a parent can yield the same tree.
We give each graph vertex a switch whose two settings become distinguishable
precisely when a marker leaf attaches there. Each edge sends a marker to one
endpoint, so the vertices receiving no markers form an independent set. Extra
markers with a private attachment option let us encode the numbers of
independent sets of every size in a single tree count.
For a circuit with $n\ge 2$ wires, the number of independent sets of size $n$
in its conflict graph counts the accepting inputs. One query followed by
polynomial-time arithmetic suffices. Lean verifies the construction, the reduction
and a polynomial verifier accepting one switching per displayed tree in the
finite-table model.

\end{abstract}

\section{Introduction}

A \emph{phylogenetic network} on a set $X$ of taxa models reticulate evolution, including hybridisation, lateral
gene transfer and introgression. Each reticulation has two parents. Choosing one parent at every reticulation (a
\emph{switching}) and suppressing degree-two vertices yields a rooted $X$-tree that the network \emph{displays}.
Write $\D(N)$ for the set of displayed trees and $D(N)=|\D(N)|$ for its size. A network with $r$ reticulations has
$2^{r}$ switchings, but several switchings may display the same tree, so $D(N)\le 2^{r}$ and the inequality can
be strict.

Linz, St~John and Semple~\cite{LSS13} proved that computing $D(N)$ is $\shP$-complete for arbitrary rooted binary
networks, even temporal ones. For \emph{normal} networks the switchings display pairwise distinct trees, so
$D(N)=2^{r}$~\cite{Willson12,SW26}. In a \emph{tree-child} network~\cite{CRV09}, every non-leaf vertex has
a child that is not a reticulation. This class allows shortcuts. Semple and Wicke~\cite{SW26} proved a
sharp lower bound on $D(N)$ for tree-child networks without underlying 3-cycles and noted that whether the
hardness of counting extends to tree-child networks remained open. Murakami and Semple~\cite{MS26} proved the sharp
upper bound $2^{n-1}-1$ for $n\ge2$ leaves and restated the question. Basire~\cite{Basire25} gave a formula for $D(N)$ on tree-child networks.
This still leaves the question of how efficiently the count can be computed.

The number of switchings that produce a given tree can vary from tree to tree.
We use this variation to encode a counting problem.

\begin{theorem}\label{thm:main}
The function $N\mapsto D(N)$ on rooted binary tree-child networks is $\shP$-complete under polynomial-time Turing
reductions. In fact, counting the accepting witnesses of any polynomial-time verifier reduces to a single
query to $D$ followed by polynomial-time postprocessing. For any simple graph on $m\ge1$ vertices,
one query to $D$ suffices to recover its entire independence polynomial in polynomial time.
The coefficient of $x^s$ counts sets of $s$ vertices with no edge between them.

\end{theorem}

\begin{corollary}\label{cor:restricted}
Theorem~\ref{thm:main} holds for tree-child networks whose underlying graph has no 3-cycle and in which every
reticulation has a leaf child. All reticulations can lie in a single blob (a maximal biconnected subgraph containing a cycle).
\end{corollary}

\paragraph{Proof idea.}
Imagine a switch that moves a leaf from the top of a path to the bottom.
If nothing branches off the path in between, suppressing the intermediate vertices
erases the difference. Attach a labelled leaf, or \emph{marker}, midway along the path
and the two choices now give different trees (Figure~\ref{fig:local}).

We give each vertex of a graph $G$ one such switch. Each edge sends a marker to
one of its endpoints. The displayed tree tells us where every marker went, but
reveals the switch setting only at vertices that received a marker. Thus an
assignment $\eta$ that occupies $k(\eta)$ vertices contributes exactly $2^{k(\eta)}$
trees, with no overlap between assignments.

Why should independent sets appear in this count? Try to keep a specified set of
vertices empty. An edge inside the set makes this impossible, since its marker
must go to one endpoint. If the set is independent, each incident edge has exactly
one way to avoid it. Expanding the count according to which vertices we require
to be empty gives a sum over independent sets. Extra private markers let us make
the weight of each set depend only on its size.

\paragraph{Organisation.}
After the preliminaries, Sections~\ref{sec:construction} and~\ref{sec:count} construct
the network and count its trees. Section~\ref{sec:algebra} decodes the answer and
proves the main results. For membership in $\shP$ we face the same ambiguity in
reverse: given a tree with several switchings, how can we accept just one of them?
Section~\ref{sec:boundary} explains the tractable cases in Table~\ref{tab:landscape}.
Section~\ref{sec:verify} reports computational checks. Appendix~A describes the Lean proofs.

\begin{table}[!ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{5.3cm}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{5.6cm}@{}}
\toprule
Class of binary networks & Complexity of $D(N)$ & Reason \\
\midrule
Normal (tree-child, no shortcuts) & $2^{r}$, linear time & distinct switchings give distinct trees~\cite{Willson12}\\
Temporal tree-child & $2^{r}$, linear time & temporal $\Rightarrow$ normal~\cite{BLS22} (Prop.~\ref{prop:temporal})\\
Level-1 tree-child & $2^{\#\text{non-triangle blobs}}$ & Cor.~\ref{cor:level1}\\
Level-$k$ tree-child & FPT in $k$ & Prop.~\ref{prop:blob} and Cor.~\ref{cor:levelk}\\
Tree-child, triangle-free, one blob, each reticulation with a leaf child & $\shP$-complete & Cor.~\ref{cor:restricted}\\
Tree-child & $\shP$-complete & Thm.~\ref{thm:main}\\
All networks (also temporal) & $\shP$-complete & Linz, St~John, Semple~\cite{LSS13}\\
\bottomrule
\end{tabular}
\caption{Counting distinct displayed trees in networks with $r$ reticulations. Hardness is under polynomial-time Turing reductions.}
\label{tab:landscape}
\end{table}

\section{Preliminaries}\label{sec:prelim}

\paragraph{Networks.} A \emph{rooted binary phylogenetic network} on $X$ is a finite acyclic digraph $N$ without
parallel arcs. It has a unique root of indegree $0$ and outdegree $2$, and every other vertex is a \emph{leaf}
(indegree 1, outdegree 0, bijectively labelled by $X$), a \emph{tree vertex} (indegree 1, outdegree 2) or a
\emph{reticulation} (indegree 2, outdegree 1). Arcs into reticulations are \emph{reticulation arcs}; the others
are \emph{tree arcs}. $N$ is \emph{tree-child} if every non-leaf vertex has a child that is a tree vertex or a
leaf. An arc $(u,r)$ into a reticulation $r$ with other parent $w$ is a \emph{shortcut} if $N$ has a directed path
from $u$ to $w$. A tree-child network without shortcuts is \emph{normal}~\cite{Willson10}.

\paragraph{Displayed trees.} A rooted binary $X$-tree is determined by its \emph{cluster set}
$\{L(w)\}$, where $L(w)\subseteq X$ is the set of leaf labels below $w$; trees are compared up to label- and
root-preserving isomorphism. A \emph{switching} $\sigma$ selects one incoming arc at every reticulation. Let
$N_\sigma$ be $N$ without the unselected arcs, and $T_\sigma$ the tree obtained from $N_\sigma$ by suppressing
vertices of in- and outdegree one (and a root of outdegree one). Write $\D(N)=\{T_\sigma\}$ and $D(N)=|\D(N)|$.
For nonempty $Y\subseteq X$, write $T|_Y$ for the minimal subtree spanning $Y$,
rooted at the lowest common ancestor of $Y$, with unary vertices suppressed.
We use the same notation before suppression, as in $N_\sigma|_X$.
Following~\cite{SW26,ISS10}, $N$ also \emph{displays} $T$ if a subdivision of $T$ can be obtained from $N$ by
deleting vertices and arcs. The two notions agree on tree-child networks.

\begin{lemma}[display notions agree]\label{lem:display}
Let $N$ be binary tree-child. For every switching $\sigma$, $N_\sigma$ is a spanning tree of $N$ whose leaves are
exactly the leaves of $N$, and the cluster set of $T_\sigma$ is $\{L_\sigma(w): w\in V(N)\}$, where
$L_\sigma(w)$ is the set of leaves below $w$ in $N_\sigma$. Moreover, $T\in\D(N)$ if and only if a subdivision of
$T$ can be obtained from $N$ by deleting vertices and arcs.
\end{lemma}

\begin{proof}
Every non-root vertex keeps exactly one incoming arc, so $N_\sigma$ is a spanning tree rooted at the root. A
non-leaf vertex keeps the arc to its tree-vertex or leaf child, so it is not a sink of $N_\sigma$. Suppression
removes only vertices whose leaf set equals that of their unique child, which gives the cluster statement. If
$T=T_\sigma$, then deleting any unary root path in $N_\sigma$ gives the required subdivision. Conversely, let $S\subseteq N$ be a subdivision of $T$
whose leaves are $X$. At each reticulation choose the incoming arc used by $S$ (a tree uses at most one), or
either arc if $S$ avoids it. Then $S\subseteq N_\sigma$. In a tree, a connected subgraph containing the leaf set
$X$ contains the unique minimal subtree spanning $X$. All directed leaves of $S$ lie in $X$, so $S$ is that subtree plus
possibly a root path. Hence $T=N_\sigma|_X=T_\sigma$.
\end{proof}

\paragraph{Counting complexity.} A function is in $\shP$ if its value on each input
is the number of accepting witness strings of a prescribed polynomial length
for a polynomial-time verifier. Here $D$ is a function from encoded networks to integers written in binary; since
$1\le D(N)\le 2^{r}$, its output has at most $r+1$ bits. We use polynomial-time Turing reductions, the notion
under which counting independent sets is $\shP$-complete~\cite{PB83,Valiant79}.
A \emph{polynomial-time metric reduction} computes one query from the input and
recovers the desired value from that input and the oracle answer, both in polynomial time.

\section{The construction}\label{sec:construction}

Let $G=(V,E)$ be a simple graph with $m\ge 1$ vertices and degrees $d_v$, and let $q=(q_v)_{v\in V}$ be
non-negative integers. We build $N(G,q)$ around one path per vertex. A shortcut
lets the leaf $b_v$ attach above or below the marker positions on the path of $v$.
Each edge supplies a marker shared by its endpoints. To give $v$ extra positions
without adding edges to $G$, we supply $q_v$ private markers, each with a separate
place to attach outside the path. A rooted binary tree, the \emph{scaffold}, joins
the vertex and private gadgets.

There are $Q=\sum_v q_v$ private markers and $c=|E|+Q$ markers in total.
Each marker needs one reticulation and each vertex needs one local switch,
giving $R=m+c$ reticulations. All leaf labels below are distinct.

\begin{description}[leftmargin=0pt,itemsep=3pt]
\item[Items.] For each edge $e=\{u,v\}$ there is a reticulation $h_e$ with leaf child $z_e$ (an \emph{edge
item}, incident to $u$ and $v$). For each $v$ and $1\le j\le q_v$ there is a reticulation $h_{v,j}$ with leaf child
$z_{v,j}$ (a \emph{padding item}, incident to $v$). The leaves $z$ are \emph{markers}.
\item[Vertex gadget $v$.] In Figure~\ref{fig:gadgets} (left), follow the path
$p_v\to x_1\to\cdots\to x_{\ell_v}\to t_v$, where $\ell_v=d_v+q_v$.
If $\ell_v=0$, use the single arc $p_v\to t_v$. Order the incident items arbitrarily
and make the reticulation of item $i$ the second child of $x_i$. The leaf $a_v$
hangs from $t_v$. The other leaf $b_v$ hangs from the reticulation $r_v$ with
parents $p_v$ and $t_v$, so $p_v\to r_v$ is a shortcut.

\item[Private gadget $(v,j)$.] A tree vertex $p_{v,j}$ with children $h_{v,j}$ and a leaf $d_{v,j}$.
\item[Scaffold.] Any rooted binary tree whose $m+Q$ leaves are identified with the gadget roots $p_v$ and
$p_{v,j}$; if $m+Q=1$, the single gadget root is the root.
\end{description}

Thus $h_e$ has one parent on the path of each endpoint of $e$, and $h_{v,j}$ has one parent on the path of $v$ and
the other equal to $p_{v,j}$ (Figure~\ref{fig:gadgets}, centre and right). Call the result $N(G,q)$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92]

  \node[tv,label=right:{$p_v$}] (p) at (0,0) {};
  \node[tv,label=right:{$x_1$}] (x1) at (0,-1.1) {};
  \node[tv,label=right:{$x_2$}] (x2) at (0,-2.2) {};
  \node[tv,label=right:{$t_v$}] (t) at (0,-3.3) {};
  \node[ret,label={[xshift=1pt]below right:{$r_v$}}] (r) at (1.3,-4.2) {};
  \node[leaf] (b) at (1.3,-5.1) {$b_v$};
  \node[leaf] (a) at (-0.7,-4.3) {$a_v$};
  \node[sret,label=left:{\scriptsize item 1}] (h1) at (-1.1,-1.7) {};
  \node[sret,label=left:{\scriptsize item 2}] (h2) at (-1.1,-2.8) {};
  \draw[arc] (0,0.6) -- (p);
  \draw[arc] (p) -- (x1); \draw[arc] (x1) -- (x2); \draw[arc] (x2) -- (t);
  \draw[arc] (t) -- (a);
  \draw[rarc] (t) -- (r);
  \draw[rarc] (p) .. controls (2.6,-0.6) and (2.6,-3.4) .. (r);
  \draw[arc] (r) -- (b);
  \draw[rarc,dashed] (x1) -- (h1); \draw[rarc,dashed] (x2) -- (h2);
  \node[font=\small] at (0.6,-5.8) {vertex gadget ($\ell_v=2$)};

  \begin{scope}[xshift=4.9cm]
    \node[tv,label=left:{$x$}] (xu) at (0,-1.5) {};
    \node[tv,label=right:{$x'$}] (xv) at (2.4,-1.5) {};
    \node[font=\scriptsize] at (0,-0.2) {path of $u$};
    \node[font=\scriptsize] at (2.4,-0.2) {path of $v$};
    \draw[arc,densely dotted] (0,-0.5) -- (xu); \draw[arc,densely dotted] (2.4,-0.5) -- (xv);
    \draw[arc,densely dotted] (xu) -- (0,-2.6); \draw[arc,densely dotted] (xv) -- (2.4,-2.6);
    \node[ret,label=right:{$h_e$}] (he) at (1.2,-2.9) {};
    \node[leaf] (ze) at (1.2,-3.9) {$z_e$};
    \draw[rarc] (xu) -- (he); \draw[rarc] (xv) -- (he); \draw[arc] (he) -- (ze);
    \node[font=\small] at (1.2,-5.8) {edge item $e=\{u,v\}$};
  \end{scope}

  \begin{scope}[xshift=10.0cm]
    \node[tv,label=left:{$x$}] (xp) at (0,-1.5) {};
    \node[tv,label=right:{$p_{v,j}$}] (pp) at (2.0,-1.0) {};
    \node[font=\scriptsize,align=center] at (0,-0.2) {path of $v$};
    \draw[arc,densely dotted] (0,-0.5) -- (xp); \draw[arc,densely dotted] (xp) -- (0,-2.6);
    \draw[arc,densely dotted] (2.0,-0.1) -- (pp);
    \node[leaf] (dd) at (2.7,-2.2) {$d_{v,j}$};
    \node[ret,label=right:{$h_{v,j}$}] (hp) at (1.0,-2.9) {};
    \node[leaf] (zp) at (1.0,-3.9) {$z_{v,j}$};
    \draw[rarc] (xp) -- (hp); \draw[rarc] (pp) -- (hp); \draw[arc] (pp) -- (dd); \draw[arc] (hp) -- (zp);
    \node[font=\small] at (1.2,-5.8) {padding item $(v,j)$};
  \end{scope}
\end{tikzpicture}
\caption{The gadgets of $N(G,q)$. Black dots are tree vertices and squares are reticulations; blue arcs are
reticulation arcs. Dashed squares on the left are the items whose second parent lies elsewhere. The arc
$p_v\to r_v$ is a shortcut.}
\label{fig:gadgets}
\end{figure}

\begin{lemma}[validity and size]\label{lem:valid}
$N(G,q)$ is a rooted binary tree-child network without parallel arcs. It has $R=m+|E|+Q$ reticulations,
$2m+|E|+2Q$ leaves and $O(m+|E|+Q)$ vertices and arcs.
\end{lemma}

\begin{proof}
Scaffold vertices, $p_v$, $x_i$, $t_v$ and $p_{v,j}$ have outdegree~2 and indegree~1 (indegree~0 only at the root).
Every reticulation has two distinct parents and one child, and leaves have indegree~1. No two arcs have the same endpoints. Each path vertex before $t_v$ has
a tree child along the path. The vertices $t_v$ and $p_{v,j}$ have leaf children,
as does every reticulation. Scaffold vertices have tree children. The scaffold,
private roots, paths in forward order, reticulations and leaves give a topological
ordering, with every vertex reachable from the root. Each vertex gadget supplies
two leaves, each edge one and each private item two.

\end{proof}

\section{The positive count identity}\label{sec:count}

Fix the marker destinations. Which local choices still change the tree?
To add the answers over all destinations, we must also show that the tree
itself reveals where each marker went.

The $c$ items and the $m$ local reticulations $r_v$ split a switching $\sigma$ into an \emph{attachment
assignment} $\eta$, which tells each marker which gadget it joins, and a local part $\rho$, where
$\rho_v=\up$ if $p_v\to r_v$ is selected and $\rho_v=\down$ if $t_v\to r_v$ is selected. Let $A_v(\eta)$ be the
set of markers whose selected parent lies on the path of $v$, and let
\[
  k(\eta)=\bigl|\{v\in V: A_v(\eta)\ne\emptyset\}\bigr|
\]
be the number of \emph{occupied} vertex gadgets.

\begin{lemma}[cluster description]\label{lem:clusters}
For every switching $\sigma=(\eta,\rho)$, the clusters of $T_\sigma$ are the singletons together with:
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item $C_v:=L_\sigma(p_v)=\{a_v,b_v\}\cup A_v(\eta)$ for each $v\in V$;
\item $L_\sigma(p_{v,j})=\{d_{v,j}\}$ or $\{d_{v,j},z_{v,j}\}$, according to the selected parent of $h_{v,j}$;
\item unions of the sets in (i) and (ii) over the gadgets below each scaffold vertex;
\item inside $C_v$, with $M_i$ the markers attached at $x_i,\dots,x_{\ell_v}$: if $\rho_v=\down$, the sets
$\{a_v,b_v\}\cup M_i$ ($1\le i\le \ell_v$) and $\{a_v,b_v\}$; if $\rho_v=\up$, the sets $\{a_v\}\cup M_i$
($1\le i\le \ell_v$).
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:display} it suffices to compute $L_\sigma(w)$ for every vertex $w$. Both parents of $r_v$ lie in
gadget $v$, so $r_v$ and $b_v$ are always below $p_v$. A marker is below $p_v$ exactly when its selected parent
is on the path of $v$, and nothing else is below $p_v$; this gives~(i). Items~(ii) and~(iii) are immediate. For
(iv): if $\rho_v=\down$ then $L_\sigma(t_v)=\{a_v,b_v\}$; if $\rho_v=\up$ then $L_\sigma(t_v)=\{a_v\}$ and
$L_\sigma(r_v)=\{b_v\}$. In both cases $L_\sigma(x_i)=L_\sigma(t_v)\cup M_i$. If $m+Q=1$ and $\rho_v=\down$, the
root $p_v$ has outdegree~1 and is suppressed; its only child $t_v$ has the same cluster $C_v$ (here $\ell_v=0$), so the cluster set is
the same.
\end{proof}

\begin{lemma}[attachment is visible]\label{lem:B}
If $\eta(\sigma)\ne\eta(\sigma')$ then $T_\sigma\ne T_{\sigma'}$.
\end{lemma}

\begin{proof}
We recover $\eta$ from the tree. Let $e=\{u,v\}$ be an edge item. If $z_e$ is attached to $u$, then $C_u$ is a
cluster containing $z_e$ and $a_u$ but not $a_v$. If it is attached to $v$, then $C_v$ is a cluster containing $z_e$
and $a_v$ but not $a_u$. Clusters of a tree are laminar, and two such clusters would meet in $z_e$ without nesting,
so exactly one of the two exists. Equivalently, $T|_{\{z_e,a_u,a_v\}}$ is the rooted triple $z_e a_u|a_v$ or
$z_e a_v|a_u$. For a padding item $(v,j)$, argue the same way with $C_v$, the cluster $\{d_{v,j},z_{v,j}\}$, and the
anchors $a_v$ and $d_{v,j}$. The argument uses only $a_u\in C_u$ and $a_v\notin C_u$. It is therefore independent
of $\rho$, of the order of items on the paths, and of the scaffold.
\end{proof}

\begin{lemma}[one or two local outcomes]\label{lem:C}
For each attachment assignment $\eta$, exactly $2^{k(\eta)}$ distinct trees are displayed by the switchings
$(\eta,\rho)$.
\end{lemma}

\begin{proof}
Fix $\eta$. If $A_v(\eta)=\emptyset$, then all $M_i$ are empty and the clusters of Lemma~\ref{lem:clusters}(iv)
inside $C_v=\{a_v,b_v\}$ are $\{a_v,b_v\}$ or $\{a_v\}$, which are already listed. Hence $\rho_v$ does not affect
any cluster, and the \emph{whole} tree is the same for both values of $\rho_v$. If $A_v(\eta)\ne\emptyset$, then
$\{a_v,b_v\}$ is a cluster when $\rho_v=\down$. When $\rho_v=\up$, the clusters containing $b_v$ are $\{b_v\}$,
$C_v\supsetneq\{a_v,b_v\}$ and scaffold unions, so $\{a_v,b_v\}$ is not a cluster. Thus $\rho_v$ is recovered as
$\down$ exactly when $\{a_v,b_v\}$ is a cluster of $T_\sigma$. For fixed $\eta$, $T_\sigma$ is therefore an injective function of
$(\rho_v)_{v\text{ occupied}}$ and does not depend on the other coordinates.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.85,level distance=8mm,sibling distance=12mm]
  \node[tv] {} child {node[leaf]{$z$}} child {node[tv]{} child{node[leaf]{$a_v$}} child{node[leaf]{$b_v$}}};
  \node[font=\small,align=center] at (0,-2.7) {marker, $\rho_v=\down$:\\ $\{a_v,b_v\}$ is a cluster};
  \begin{scope}[xshift=5.2cm]
  \node[tv] {} child {node[leaf]{$b_v$}} child {node[tv]{} child{node[leaf]{$z$}} child{node[leaf]{$a_v$}}};
  \node[font=\small,align=center] at (0,-2.7) {marker, $\rho_v=\up$:\\ $\{a_v,z\}$ is a cluster};
  \end{scope}
  \begin{scope}[xshift=10.4cm]
  \node[tv] {} child {node[leaf]{$a_v$}} child {node[leaf]{$b_v$}};
  \node[font=\small,align=center] at (0,-2.7) {no marker:\\ same tree for both choices};
  \end{scope}
\end{tikzpicture}
\caption{The subtree on $C_v$ for a gadget with one item. With a marker $z$ attached, the two choices at $r_v$
display different trees; with no marker they display the same tree.}
\label{fig:local}
\end{figure}

\begin{proposition}\label{prop:identity}
$\displaystyle D(N(G,q))=\sum_{\eta\in\{0,1\}^{c}}2^{k(\eta)}$. \hfill (1)
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:B} the families $\{T_{(\eta,\rho)}\}_\rho$ for different $\eta$ are disjoint, and by
Lemma~\ref{lem:C} the family for $\eta$ has $2^{k(\eta)}$ members.
\end{proof}

Identity (1) is a sum of positive terms over disjoint fibres. It needs no inclusion--exclusion over collisions,
because the construction decides exactly which switchings collide.

\newpage
\section{The one-query reduction and membership in \texorpdfstring{$\shP$}{\#P}}\label{sec:algebra}
\subsection{From the count to independent sets}

In (1) an occupied vertex contributes a factor of two and an empty vertex
contributes one. Writing the latter as $2-1$ lets us count assignments that
leave a prescribed set empty. Other vertices may be empty as well.

\begin{lemma}\label{lem:indep}
Let $\mathcal I(G)$ be the family of independent sets of $G$. Then
\[
 D(N(G,q))=2^{R}\sum_{I\in\mathcal I(G)}\ \prod_{v\in I}\bigl(-2^{-(d_v+q_v+1)}\bigr). \tag{2}
\]
\end{lemma}

\begin{proof}
Let $E_v(\eta)$ be 1 if $A_v(\eta)=\emptyset$ and 0 otherwise.
Then $2^{k(\eta)}=\prod_v(2-E_v(\eta))$. Choosing the term $-E_v$ at each
vertex of $I$ and the term $2$ elsewhere gives
\[
 \sum_\eta 2^{k(\eta)}
 =\sum_{I\subseteq V}(-1)^{|I|}2^{m-|I|}
   \,\#\{\eta:A_v(\eta)=\emptyset\ \text{for all }v\in I\}.
\]

We can count the assignments in braces one item at a time. Each item must choose a destination outside $I$. An edge item with both
endpoints in $I$ has no such choice, an item with exactly one destination in $I$ has one, and any other item has
two. So the count is $0$ unless $I$ is independent. If $I$ is independent, each $v\in I$ forces exactly its
$d_v+q_v$ incident items, and these are distinct for distinct $v$. The count is then
$2^{c-\sum_{v\in I}(d_v+q_v)}$, and $R=m+c$ gives~(2).
\end{proof}

The weight in (2) depends on the number of marker positions at $v$.
Equalising those numbers makes the contribution of $I$ depend only on $|I|$.
We choose the common number large enough to keep successive coefficients separate.

\begin{lemma}[one query]\label{lem:interp}
Set $q_v=m-d_v$ and put $B=2^{m+1}$. For $D=D(N(G,q))$,
\[
 |\mathcal I(G)| = \bigl((-1)^m 2^{|E|} D\bigr)\bmod (B+1). \tag{3}
\]
Here and below the remainder is nonnegative.
\end{lemma}
\begin{proof}
Each vertex now has exactly $d_v+q_v=m$ incident items. To count the items
without counting a shared marker twice, start with the $m^2$ ordered pairs $(v,w)$. An edge uses two opposite pairs for one shared item.
Each remaining pair, including $(v,v)$, gives a private item at $v$.
Thus $c=m^2-|E|$ and $R=m(m+1)-|E|$. Every factor in~(2) is $-1/B$, so
\[
 (-1)^m 2^{|E|} D=\sum_{I\in\mathcal I(G)}(-B)^{m-|I|}.
\]
Since $-B\equiv1\pmod{B+1}$, the right side reduces to the number sought.
There are at most $2^m<B+1$ independent sets.
\end{proof}

\begin{remark}[recovering all sizes]\label{rem:digits}
Let $i_s$ count independent sets of size $s$, so the independence polynomial is
$I_G(x)=\sum_{s=0}^m i_s x^s$. Grouping the preceding sum by size gives
\[
 z=(-1)^m2^{|E|}D=\sum_{s=0}^m i_s(-B)^{m-s},
 \qquad 0\le i_s\le \binom ms\le 2^m<B.
\]
Modulo $B+1$ all the powers become one, which gives the total. Modulo $B$
only the constant term survives, which gives $i_m$. To expose the next digit,
subtract the remainder $a$ and divide by $-B$. In other words, write
\[
 z=(-B)z_{\rm next}+a,\qquad 0\le a<B,\qquad z_{\rm next}=(a-z)/B.
\]
Repeating gives $i_m,i_{m-1},\ldots,i_0$ in that order. This rule uses the
nonnegative Euclidean remainder even when $z$ is negative.
\end{remark}

\newpage
\begin{example}[the three-vertex path]\label{ex:p3}
Take the path $0$--$1$--$2$. Its only independent pair is $\{0,2\}$, so we
expect $I_G(x)=1+3x+x^2$. Without padding, the three local switches and two markers give $R=5$.
The markers have four possible assignments.
\begin{center}\small
\begin{tabular}{@{}cccc@{}}
\toprule
$z_{01}$ attached to & $z_{12}$ attached to & occupied gadgets & trees $2^{k(\eta)}$\\
\midrule
0 & 1 & $\{0,1\}$ & 4\\
0 & 2 & $\{0,2\}$ & 4\\
1 & 1 & $\{1\}$ & 2\\
1 & 2 & $\{1,2\}$ & 4\\
\midrule
\multicolumn{3}{r}{$D(N(P_3,0))$} & 14\\
\bottomrule
\end{tabular}
\end{center}
The third row is the only one in which both markers arrive at the same vertex.
Only the middle switch is then visible. Each of its two settings gives a tree
with four switchings. Each of the other twelve trees has two switchings,
accounting for all $2^5=32$ switchings. Equation~(2) gives the same count. The endpoints have weight $-1/4$
and the middle vertex has weight $-1/8$. Only the endpoints can contribute
together, giving the last term in
\[
 32\left(1-\tfrac14-\tfrac18-\tfrac14+\tfrac1{16}\right)=14.
\]

Now add $q=(2,1,2)$ private markers so that each vertex has three positions.
Then $R=10$, $B=16$ and the oracle returns $D=2^{10}(1-3/16+1/256)=836$.
The signed integer $z=-4D=-3344$ has remainder $5$ modulo $17$, giving the
total number of independent sets. To recover their sizes we use $16$ instead.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Size $s$ & Current $z$ & Remainder $a$ & Next $z$\\
\midrule
3 & $-3344$ & 0 & 209\\
2 & 209 & 1 & $-13$\\
1 & $-13$ & 3 & 1\\
0 & 1 & 1 & 0\\
\bottomrule
\end{tabular}
\end{center}
The digits give $1+3x+x^2$. In particular, the two endpoints form the sole independent pair.
The sign matters in the third row because $-13=(-16)\cdot1+3$.
Rounding the quotient of $-13$ by $16$ towards zero would lose the empty set.
\end{example}

\begin{lemma}[bit complexity]\label{lem:bits}
The query has $O(m^2)$ vertices. Construction and decoding take polynomial time.
\end{lemma}
\begin{proof}
A scan of the ordered pairs produces all incident lists. The scaffold has at most $m+m^2$ leaves.
The answer has at most $R+1$ bits since there are $2^R$ switchings.
A shift by $|E|$ places, a possible sign change and division by the $(m+2)$-bit modulus
use integers with at most $m(m+1)+1$ bits in absolute value. Each of the
$m+1$ digit steps divides by $B$ and negates the quotient. The magnitude
cannot increase, so the full scan also takes polynomial time.
\end{proof}

\begin{remark}[cubic sources]
With several queries we can reduce the largest network used on a cubic graph.
The one-query construction uses $m^2-m/2$ reticulations here. Interpolation
roughly halves the leading term. Indeed, for 3-regular graphs, $3|I|\le3(m-|I|)$ by counting edges out of an independent set.
The unpadded network already evaluates the independence polynomial at $-1/16$ after division by $2^R$.
Uniformly adding $s=0,\ldots,\lfloor m/2\rfloor$ private items per vertex gives distinct points
$-2^{-4-s}$. Interpolation at these points suffices by the degree bound.
For these smaller queries $R\le m^2/2+5m/2$. Counting independent sets remains
$\shP$-complete on this class~\cite[Thm.~3.1]{Greenhill00}.
\end{remark}

\newpage
\subsection{One accepting switching per tree}\label{sec:verifier}

Guessing $r$ bits counts switchings. To count trees in any binary tree-child
network, we could guess a canonical tree and test containment~\cite{ISS10}.
Instead we select one switching per tree.

Order the reticulations. We accept $s$ exactly when it is lexicographically
first among the switchings $t$ with $T_t=T_s$, taking $0$ before $1$.
This set of switchings, the \emph{fibre} of $s$, admits a description by
constraints on pairs of bits. We will use the resulting 2-CNF formula to
determine which bits must change together.

\paragraph{The pair test.}
Write $H_s=\{L_s(w):w\in V(N)\}$ for the cluster hierarchy of $T_s$ and fix
$H=H_s$. Two intersecting clusters of $H$ are nested. Also, every vertex $u$
has an \emph{anchor} $\alpha_u$, a leaf reached by following tree arcs alone.
Such a leaf exists by the tree-child condition and stays below $u$ in every switching.

A literal $a=(i,\varepsilon)$ says that switch $i$ chooses input $\varepsilon$. Let $E_a$ contain
all tree arcs and just that one reticulation arc. A dummy symbol $\bot$, present
in every switching, gives the tree arcs alone. Write $L_a(u)$ for the leaves
reachable from $u$ using $E_a$.

In the pair $(a,b)$, $a$ selects the split and $b$ determines which leaves
we inspect. For each vertex with distinct children $u,v$ in $E_a$, require
\[
 \text{disjoint } A,B\in H \quad\text{with}\quad
 L_b(u)\subseteq A,\qquad L_b(v)\subseteq B.
\]
Test all ordered pairs of literals of $t$, including repetitions and the dummy.
A failed test forbids the joint choice of $a$ and $b$. For two switch literals
this is the clause $\neg a\lor\neg b$. A test with the dummy can impose a
one-bit restriction. Thus the constraints have at most two literals per clause.

\begin{lemma}[pairwise characterisation of a fibre]\label{lem:pairs}
$T_t=T_s$ if and only if every ordered pair of literals of $t$ passes the test for $H_s$.
\end{lemma}
\begin{proof}
If $T_t=T_s$, use the two full child clusters in $N_t$ as witnesses.
Conversely, suppose all pairs pass. Let $M_t(u)$ be the union of $L_b(u)$
over the literals of $t$, including $\bot$. These are precisely the leaves
reachable from $u$ in $N_t$ by paths using at most one reticulation arc.

\emph{Separate the two sides of a split.}
Every split $x\to u,v$ in $N_t$ occurs in some $E_a$, since at most one child
is a reticulation. For each $b$ choose witnesses $A_b,B_b$ for this split.
Every $A_b$ contains $\alpha_u$ and excludes $\alpha_v$. Thus the $A_b$ are
nested and the largest, $A^*$, contains $M_t(u)$. Similarly the largest $B^*$
contains $M_t(v)$. If $A^*$ and $B^*$ met, one would contain the other and
hence both anchors, a contradiction.

\emph{Pass from short paths to all descendants.}
We claim that if $C\in H$ contains $M_t(x)$, it contains $L_t(x)$.
Induct upwards from the leaves, where the claim is immediate. For a child $u$
reached by a tree arc, $M_t(u)\subseteq M_t(x)$. If $u$ is a reticulation child,
$x$ has a second child $v$ reached by a tree arc. Both anchors belong to $M_t(x)$,
since reaching either uses at most one reticulation arc. For this split $x\to u,v$,
take the witnesses $A^*,B^*$ constructed above. Then $A^*$ meets $C$ at $\alpha_u$ but misses $\alpha_v\in C$. Nesting forces $A^*\subseteq C$,
so again $M_t(u)\subseteq C$. Applying the induction hypothesis to each child
proves the claim. In particular $A^*,B^*$ separate the full child clusters at every split.

\emph{Recover the hierarchy.}
For $C\in H$, take a lowest vertex of $N_t$ whose descendant set contains $C$.
A leaf gives equality. A unary vertex would have the same descendant set as
its child, contrary to minimality. Hence in the remaining case there are two
children, and minimality forces $C$ to meet both child clusters. Each separating witness meets $C$ and misses part of it, so both lie
inside $C$. Together they cover all descendants of the vertex, giving equality.
Thus $H\subseteq H_t$. At every split of $N_s$ the two child clusters now
belong to $H_t$ and themselves serve as disjoint witnesses. The same lowest-vertex
argument with $s$ and $t$ interchanged gives $H_t\subseteq H$.
\end{proof}

\newpage
\paragraph{Which flips are forced?}
Suppose we flip bit $i$ of $s$. If keeping bit $j$ unchanged would violate a
pair test, we must flip $j$ as well. In the \emph{implication graph} on switch
indices draw $i\to j$ for $i\ne j$ whenever this happens in either order of
the two indices. Let $F_i$ contain $i$ and every index reachable from it.
We still have to retest the proposed assignment, since a constraint can forbid
flipping two bits together.

\begin{lemma}[canonical representative test]\label{lem:first}
For each $i$ with $s_i=1$ and no earlier index in $F_i$, flip exactly the bits
in $F_i$ and retest all pairs against $H_s$. The switching $s$ is first in
its fibre if and only if none of these trials passes.
\end{lemma}
\begin{proof}
A passing trial belongs to the fibre by Lemma~\ref{lem:pairs} and first differs
at $i$, changing a one to a zero. Conversely, let $t$ be an earlier member of
the fibre and $i$ its first difference from $s$. Every implication out of a
changed bit forces another change. Hence $t$ differs from $s$ throughout $F_i$,
which therefore contains no earlier index.

In the trial for $i$, pairs inside $F_i$ agree with $t$ and pairs outside it
agree with $s$. A failed pair between a flipped bit and an unchanged switch, in either
order, would give an edge leaving $F_i$, contradicting reachability. A test involving
the dummy agrees with $s$ or $t$ since the dummy is fixed. Thus the trial passes.
\end{proof}

\subsection{From accepting inputs to one coefficient}

The decoder lets us ask for independent sets of a chosen size. We use this
freedom to enforce one choice per circuit wire. A choice records just enough
information for a conflict between two wires to be detected by a single edge.

\begin{lemma}[circuit records]\label{lem:records}
Given a Boolean circuit with $n\ge2$ wires, each an input or the output of
a binary gate, we can construct in polynomial time a graph on $8n$ vertices
whose independent sets of size $n$ correspond bijectively to accepting inputs.
\end{lemma}
\begin{proof}
Number the wires in topological order. A gate may read the same earlier wire
twice. For each wire $i$ create eight vertices, called \emph{records}
$(i,b,u,v)$, one for each triple of bits. Here $b$ proposes the value on wire
$i$ and $u,v$ propose the values read by its gate. For an input wire require
$u=v=0$, so that each input value has only one valid record. For a gate require
$b$ to be the truth-table value at $(u,v)$. At the output wire also require $b=1$.

Join two distinct records if they describe the same wire, if either is invalid,
or if either reads the other's wire with an inconsistent value. An invalid record
is adjacent to every other vertex, so it can occur only in a singleton independent
set. Since $n\ge2$, a size-$n$ independent set selects exactly one valid record
per wire. The consistency tests make these records an accepting evaluation.
Conversely every accepting input, including values of unused inputs, determines
the records uniquely in topological order. A scan of all record pairs suffices
to construct the graph.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Membership.} Guess one bit per reticulation. Lemmas~\ref{lem:pairs}
and~\ref{lem:first} accept exactly one string per tree. Reachability uses Boolean
matrix updates. All remaining work consists of a fixed nesting of scans over vertices,
reticulations and bits. Even replacing every indexed lookup by a linear scan
on a tape leaves the running time polynomial.

\emph{One query for a graph.} Lemma~\ref{lem:interp} recovers the total number
of independent sets. Remark~\ref{rem:digits} recovers the whole independence
polynomial from the same answer. Lemma~\ref{lem:bits} bounds both construction
and decoding time.

\newpage
\emph{Hardness.} Counting independent sets already gives hardness under Turing
reductions~\cite{PB83,Valiant79}. To obtain the stronger metric reduction,
fix the instance of a polynomial-time verifier and make its witness bits the
free inputs of a circuit. A deterministic single-tape computation of time $T$
uses $O(T)$ cells when $T$ includes the input length. Each cell records its symbol
and any head state. The next contents of a cell depend only on it and its two
neighbours, with fixed boundary symbols and absorbing halts. Unrolling $T$ layers
and testing acceptance takes polynomial time and introduces no new free bits.
Use binary gates for these fixed Boolean functions. If there are no witness bits,
introduce one bit required to be false. Add an identity gate if necessary to
ensure $n\ge2$ wires.

Apply Lemma~\ref{lem:records}. For the graph on $m=8n$ records the size-$n$
coefficient counts precisely the accepting witnesses. The single query just
described therefore suffices.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:restricted}]
Use the padded query $N(G,q)$ of Lemma~\ref{lem:interp}, with $q_v=m-d_v$.
Every reticulation has a leaf child, and each vertex path has $\ell_v=m\ge1$
intermediate vertices. The tree arcs form a forest,
so any triangle contains a reticulation. The neighbours of $h_e$ ($x$, $x'$, $z_e$), of $h_{v,j}$ ($x$, $p_{v,j}$,
$z_{v,j}$) and of $r_v$ ($p_v$, $t_v$, $b_v$) are pairwise non-adjacent, since $p_v$ and $t_v$ are separated by $m$ intermediate vertices.

Choose a scaffold whose root separates all vertex gadgets from all private gadgets.
Each private marker gives an undirected cycle through the root, following the scaffold
from its private parent to the corresponding vertex gadget and returning via the marker reticulation.
These cycles share the two root edges, hence belong to one blob.
Each vertex has a private marker from its diagonal pair.
The local cycle through $r_v$ shares a path edge with that marker cycle, since the marker
parent is strictly below $p_v$. This brings every vertex spine into the blob.
Adding an edge marker joins two distinct vertices of the blob by a new two-edge path,
so it too lies in the blob. This choice of scaffold works even when $G$ is disconnected.
\end{proof}

\section{Where the hardness lives}\label{sec:boundary}

Two features of the construction are worth separating. A shortcut lets a local
switch become invisible. Many reticulations in one blob let those switches
interact through the markers.
Temporal consistency rules out the shortcuts. Bounding the number of reticulations
in each blob instead lets us count locally, using the decomposition employed for
tree containment~\cite[Obs.~1]{ISS10}.

\begin{proposition}[temporal tree-child networks are normal; known~\cite{BLS22,Steel16}]\label{prop:temporal}
Call $N$ \emph{temporal} if some $\tau:V(N)\to\mathbb R$ satisfies $\tau(u)<\tau(v)$ for tree arcs and
$\tau(u)=\tau(v)$ for reticulation arcs~\cite{BSS06}. A temporal binary tree-child network has no shortcut. It is
therefore normal, and $D(N)=2^{r(N)}$ by~\cite{Willson12}.
\end{proposition}

\begin{proof}
Suppose $(u,r)$ is a shortcut: $r$ has another parent $w$, and $P$ is a directed path from $u$ to $w$. The vertex
$w$ is not a reticulation, since its only child would be the reticulation $r$, violating the tree-child condition. Nor is $w$ the root. So the last
arc of $P$ is a tree arc. Along $P$, $\tau$ never decreases and it increases on that arc, so $\tau(u)<\tau(w)$.
This contradicts $\tau(u)=\tau(r)=\tau(w)$.
\end{proof}

So collisions in a tree-child network require shortcuts, and a shortcut can never be time-consistent. In
$N(G,q)$ no reticulation lies below another. Hardness therefore needs neither nested reticulations nor long reticulation chains, only shortcuts
that share markers.

A \emph{blob} of $N$ is a maximal 2-connected subgraph of the underlying undirected graph that contains a cycle,
and the \emph{level} of $N$ is the maximum number of reticulations in a blob. Since degrees are at most~3, distinct
blobs are vertex-disjoint, and every arc outside the blobs is a cut arc.

\begin{proposition}[blob factorisation]\label{prop:blob}
Let $N$ be binary tree-child with blobs $B_1,\dots,B_b$. Let $\widetilde B_i$ be $B_i$ with every arc leaving
$B_i$ replaced by an arc to a new leaf. Then each $\widetilde B_i$ is a binary tree-child network, and
\[
 D(N)=\prod_{i=1}^{b}D(\widetilde B_i).
\]
\end{proposition}

\begin{proof}
Let $(u,v)$ be a cut arc with $v$ not a leaf.
\begin{itemize}[itemsep=1pt]
\item \emph{$v$ is not a reticulation.} If $v$ had another parent $w$, then by acyclicity $u$ and $w$ would both be joined to the
root without using $(u,v)$, so deleting $(u,v)$ would not disconnect the graph.
\item \emph{$(u,v)$ is the only arc entering $N_v$}, the set of descendants of $v$. An arc $(z,y)$ with $y\in N_v$
and $z\notin N_v$ would close a cycle through $(u,v)$ in the underlying graph.
\end{itemize}
Hence $N_v$ is a binary tree-child network on its leaf set $X_v$, which is non-empty by the tree-child property.
Every switching of $N$ is a pair $(\sigma',\sigma_v)$ of switchings of $N/N_v$ and $N_v$, where $N/N_v$ replaces
$N_v$ by a leaf $x^{*}$. In each $T_\sigma$, $X_v=L_\sigma(v)$ is a cluster, $T_\sigma|_{X_v}=T_{\sigma_v}$, and
contracting $X_v$ to $x^{*}$ gives $T_{\sigma'}$. So grafting $(T',T'')\mapsto T'[x^{*}\leftarrow T'']$ is a
bijection $\D(N/N_v)\times\D(N_v)\to\D(N)$, and $D(N)=D(N/N_v)\,D(N_v)$.

Applying this to every cut arc leaves the networks $\widetilde B_i$ and pieces that are trees, each of which
displays exactly one tree.

It remains to check that $\widetilde B_i$ is binary tree-child. The orientation of $B_i$ is acyclic, so some $s\in B_i$ has no incoming arc inside $B_i$. Its
in-arc $(a,s)$, if $s$ is not the root, is a cut arc. All of $B_i$ lies on the side of $s$, and every directed
path from the root into $B_i$ uses $(a,s)$. If a second vertex $y\in B_i$ had its in-arc $(a',y)$ outside $B_i$,
then $a'$ would be a descendant of $s$. That arc would close a cycle with a path from $s$ to $a'$ and a path from
$y$ to $s$ inside $B_i$, contradicting that it is a cut arc. So $s$ is the unique source. It has both out-arcs in
$B_i$, since a 2-connected graph on at least three vertices has minimum degree~2. A reticulation of $B_i$ has both
in-arcs in $B_i$, because cut arcs do not enter reticulations. Every vertex keeps its tree or leaf child, either
inside $B_i$ or as a new leaf.
\end{proof}

\begin{corollary}[level $k$]\label{cor:levelk}
On level-$k$ binary tree-child networks with $n$ vertices, $D(N)$ is computable in
$O(2^k n\log n)$ elementary operations plus the cost of multiplying the blob counts.
\end{corollary}
\begin{proof}
Depth-first search finds the blobs. In each blob network $\widetilde B_i$ of size $s$, order children by minimum descendant
leaf index in a postorder traversal of each suppressed tree. Write the resulting parenthesised tree
with local leaf indices using $O(s\log n)$ bits. Insert this string into a binary trie, counting
new terminal strings. A pointer step costs one operation. A blob with at most $k$ reticulations displays at most $2^k$ trees,
so each increment uses at most $k+1$ bit operations (also at most $s+1$). The total size of the blob networks is $O(n)$.
The product has at most $r+1$ bits. Even schoolbook multiplication therefore gives
fixed-parameter tractability. More precisely, with unit-cost arithmetic on counts, the
whole computation takes $O(2^k n\log n)$ operations.
\end{proof}

\newpage
\begin{corollary}[level 1]\label{cor:level1}
If $N$ is a level-1 binary tree-child network, then $D(N)=2^{t}$, where $t$ is the number of blobs with at least
four vertices.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:blob} it suffices to treat one blob $\widetilde B$. It is a cycle with source $\rho$ and
reticulation $r$, consisting of two directed paths $\rho\to\ell_1\to\dots\to\ell_a\to r$ and
$\rho\to y_1\to\dots\to y_b\to r$ with $a+b\ge1$ (no parallel arcs). Every $\ell_i$ and $y_i$ has a leaf $\lambda_i$
or $\mu_i$ off the cycle, and $r$ has a leaf child $\beta$. By symmetry let $a\ge b$, so $a\ge1$.
\emph{Triangle} ($a=1,b=0$): selecting $\ell_1\to r$ suppresses $\rho$ and gives the cherry $\{\lambda_1,\beta\}$;
selecting $\rho\to r$ suppresses $\ell_1$ and gives the same cherry. \emph{Otherwise} $a+b\ge2$. Selecting
$\ell_a\to r$ makes $\{\lambda_a,\beta\}$ a cluster. When $\rho\to r$ or $y_b\to r$ is selected instead, the clusters
containing $\beta$ are $\{\beta\}$, the sets $\{\beta\}\cup\{\mu_i\}_{i\ge j}$ along the $y$-path and the whole leaf
set. None of these equals $\{\lambda_a,\beta\}$: the whole leaf set has at least three elements because
$a+b\ge2$, and the others omit $\lambda_a$. So the two switchings differ, and $D(\widetilde B)=2$.
\end{proof}

\subsection*{Interaction between shortcuts}
For the constructed networks, (2) gives a $2^{O(\mathrm{tw}(G))}\mathrm{poly}(n)$
algorithm given an optimal tree decomposition of $G$, where $\mathrm{tw}(G)$
is the treewidth of $G$.
Keep one entry per independent subset of the current bag, multiplying each vertex weight
once at its forget step. Join nodes multiply matching entries.
Whether arbitrary tree-child networks admit a similarly useful measure of interaction remains open.

\section{Computational checks}\label{sec:verify}

\paragraph{Direct enumeration.}
A reference script compared switched trees with (1) and (2) on 674 networks
with varying scaffolds and at most 13 reticulations. All counts agreed across
$1{,}210{,}852$ switchings. For the padded query we checked validity, triangle
exclusion and decoding on every labelled simple graph of orders one to three
and on $K_4$ ($30{,}308$ switchings). Selected results follow.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Graph & Private items & Switchings & Distinct trees & Independent sets\\
\midrule
One vertex & 1 & 4 & 3 & 2\\
Two isolated vertices & 4 & 64 & 49 & 4\\
$K_2$ & 2 & 32 & 24 & 3\\
$P_3$ & 5 & 1,024 & 836 & 5\\
$K_3$ & 3 & 512 & 416 & 4\\
$K_4$ & 4 & 16,384 & 14,336 & 5\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Separate arithmetic check.}
Starting with the empty occupied set, process each marker in turn.
For each possible destination, add the current multiplicity to the updated occupied set,
leaving the set unchanged for a private destination. Weight each final multiplicity by
two to the number of occupied vertices. On all $33{,}868$ labelled graphs of orders zero through six,
the remainder in~(3) and every size digit agreed with direct subset enumeration.
Order zero tests only the algebra. This test starts from~(1), so it cannot detect a mistake
in the network interpretation of that equation.

\paragraph{Verifier checks.}
On 65 generated networks the pair tests agreed with cluster equality for all
5,264 ordered pairs of switchings. Among 460 switchings exactly the first in
each fibre passed the verifier. For 224 one-gate circuits with $n=2$ or $3$
wires, we varied truth tables, ordered inputs and output wires. Direct counts
of accepting inputs agreed with counts of size-$n$ independent sets in the
graph of Lemma~\ref{lem:records}.

\clearpage
\appendix
\section{Lean correspondence}
\noindent\ifx\PalomarID\empty\else\textbf{Palomar record.} \PalomarID\qquad\fi\href{https://github.com/lixiviant-ai/palomar-tree-child-count/tree/a045f6ede65401e4c549f7a84cde52171cb28ddf}{Lean sources (\texttt{a045f6ede654})}.

\paragraph{How to read the formalization.}
The standalone specification in \texttt{DisplayedTrees} states the results
selected for comparison. The proof library in \texttt{TreeChildCount} proves
them and supplies the supporting algorithms and lemmas. In the general model
terminal vertices serve as labels. The construction identifies these vertices
with anchors and markers by a bijection.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4cm}>{\raggedright\arraybackslash}p{10.2cm}@{}}
\toprule
Result & Compared declarations\\
\midrule
General display & \texttt{display\_iff}\\
Marker pairs & \texttt{route\_distinct}, \texttt{route\_deg}, \texttt{route\_indep}, \texttt{item\_card\_eq}, \texttt{route\_private}\\
Subdivided input & \texttt{network\_valid}, \texttt{retained\_subgraph}, \texttt{deletion\_clusters}, \texttt{reach\_clusters}\\
Visibility and (1) & \texttt{clusters\_eq\_iff}, \texttt{displayed\_eq}\\
Algebra and decoding & \texttt{count\_eq\_weighted\_indep}, \texttt{modular\_count}, \texttt{one\_query}, \texttt{path\_recovery}, \texttt{shift\_recovery}, \texttt{answer\_bound}, \texttt{all\_sizes}, \texttt{recover\_from\_deletions}\\
Suppressed switchings & \texttt{suppression}, \texttt{reduced\_recovery}\\
Binary query and size & \texttt{binary\_count}, \texttt{bridge}, \texttt{query\_size}\\
Membership & \texttt{fibre\_test}, \texttt{canonical\_switchings}, \texttt{table\_membership}\\
Circuit reduction & \texttt{source\_reduction}, \texttt{source\_table}, \texttt{source\_edges}, \texttt{circuit\_hardness}, \texttt{verifier\_reduction}\\
Connected source & \texttt{single\_blob}, \texttt{conflict\_single\_blob}\\
Regular sources & \texttt{regular\_half}, \texttt{regular\_budget}, \texttt{regular\_interpolation}\\
Structural results & \texttt{normal\_count}, \texttt{temporal\_count}, \texttt{bridge\_count}, \texttt{decompose}, \texttt{level\_one}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Binary input.}
Lean joins the gadgets in a fixed caterpillar, a binary tree whose internal
vertices form a path. Each spine initially
has a position for every item. Suppress the last unary scaffold vertex and all
nonincident positions, retaining every reticulation and every input parent.
The formal proof commutes this operation with selection of the retained inputs
and preserves the cluster family. In particular the query before switching is
binary tree-child, triangle-free, with only leaf children at reticulations and
at most $7(m+m^2)$ vertices. The empty source is only an algebraic convention.

\paragraph{One blob for the formal construction.}
The proof of Corollary~\ref{cor:restricted} chooses the scaffold freely.
Lean uses the fixed order above, so we give a second argument for connected
source graphs. The graph of Lemma~\ref{lem:records} is connected because
a record assigning zero to the output conflicts with every other record.
Suppose deletion of a vertex separates two surviving reticulations. Colour the
remaining components with two colours distinguishing them. Give the deleted
vertex a majority colour among its neighbours. Its degree is at most three, so
at most one edge crosses colours. Every edge on a cycle is monochromatic.
In particular each reticulation and both parents have one colour, since the
parents are joined via their paths from the root avoiding the reticulation.
The local cycle through $r_v$ gives one colour to the entire spine.
Edge markers propagate that colour across the connected source and private
markers inherit it. This contradicts the separation. Thus all reticulations lie
in a common block, which contains a cycle.

\paragraph{Two decoders.}
The modular proof uses $2(-2^m)\equiv1$ modulo $B+1$.
The signed shift uses $R+|E|=m(m+1)$. The formal scan lists $m+1$ signed integers,
each of magnitude at most $2^{m(m+1)}$. Its entry at zero-based index $m-s$
gives the size-$s$ coefficient upon taking the Euclidean remainder modulo $B$.

\clearpage
\subsection*{Computational interpretation}

\paragraph{Verifier.}
The predicate \texttt{TableCost} assigns a cost to each permitted operation
on Boolean tables and combines those costs across a program. In the library, \texttt{Machine.boolean\_membership} supplies
one program for all vertex and reticulation domains. Its depth is 32.
It reads the full and tree-arc matrices, the ordered parent pairs and the guessed
bits. The tree-arc matrix is obtained by clearing columns indexed by reticulations.
The Boolean interpreter implements every reachability gate by initialising
the diagonal and arc matrix and then applying one update per ordered triple.
The correctness theorem covers lists enumerating each domain once.
Counting both branches and charging the full scan and closure schedules gives
the conservative bound $(|V|+r+8)^{97}$ on table operations.
This exponent is only a certificate of polynomial growth.

\paragraph{Hardness.}
For $m=8n$ records the library theorem \texttt{reduction\_cost} connects the
wire table, the conflict matrix, the enumerated network and the signed remainder.
Each temporary row names a possible vertex. The rows retained after compression
correspond bijectively to the vertices of the binary network, preserving adjacency. There are at most $8(m+1)^3$ temporary rows. With intermediate
tables stored, the sum of record, pair, construction and digit scan budgets
is at most $2205(m+1)^{10}$, excluding the oracle. The construction uses rank
tables for the finite enumerations. Scan vertex pairs in increasing order,
keeping increasing edges and both orders of nonedges, with one diagonal entry
per vertex. List vertex components before item components.
Forming both rank tables from these lists costs at most $2(m+m^2)^2$ additional pair scans. Each scan iteration involves a bounded
number of indexed operations or one arithmetic step on a polynomial-length
integer. The combined library theorem \texttt{sharpP\_complete} counts subdivisions directly
on the surviving matrix rows. Relabelling by the address bijection preserves this count.
The family reduction permits any oracle correct on the restricted networks. It applies pointwise even without a uniformity
hypothesis. For the complexity conclusion the circuits must be produced
uniformly, as in the unrolling argument.

\paragraph{Structural bounds.}
Lean derives the product at an arbitrary cut arc, including validity of the two
smaller networks for a nonterminal cut. It tests the level bound by requiring
every set of reticulations pairwise inseparable by a third vertex to have size
at most $k$. With $v$ vertices, recursive splitting yields total piece size at most
$2(v-1)$, at most $(v-1)2^k$ local switching trials and at most $2(v-1)2^k$
vertex visits for one traversal per trial. For level one the library verifies both the cycle
argument and a direct formula on the network. The exponent counts reticulations
whose parents are nonadjacent. An immediate shortcut gives a triangle. A longer
one has a distinguishing side branch. The interaction-graph recurrence is also
verified on a supplied nice decomposition, with at most $2^{k+1}$ states per
bag of width $k$. With $m$ vertices and $c$ items, the verified row values
have a representation $z/2^e$ with $|z|\le 2^{2m+2c}$ and $e\le m+2c$.

\paragraph{Boundary of the checks.}
The complexity proofs use finite tables and Boolean verifier circuits.
The conversion from tape computations to uniform circuits, simulation of
indexed operations and integer arithmetic on tapes, the sharper traversal
and trie time analysis, and the finite experiments are separate arguments.
No runtime bound is asserted for Lean itself. The regular-source interpolation uses path counts.
Cubic hardness uses the cited result.

\paragraph{Authorship and verification.}
The contributor directed the research. GPT-6.3 Astra and Gemini Neon assisted with the argument, manuscript and Lean formalization. No independent human review of the formalization is claimed.


\clearpage
\begin{thebibliography}{99}\small
\bibitem{BSS06} M.~Baroni, C.~Semple and M.~Steel. Hybrids in real time. \emph{Syst.\ Biol.} 55(1):46--56, 2006.
\href{https://doi.org/10.1080/10635150500431197}{doi:10.1080/10635150500431197}.
\bibitem{Basire25} S.~Basire. \emph{Enumerating Displayed Trees in Tree-Child Phylogenetic Networks}. Master's
thesis, University of Canterbury, 2025. (Cited via~\cite{SW26}. We did not consult the thesis.)
\bibitem{BLS22} F.~Bienvenu, A.~Lambert and M.~Steel. Combinatorial and stochastic properties of ranked tree-child
networks. \emph{Random Struct.\ Algorithms} 60(4):653--689, 2022. \href{https://doi.org/10.1002/rsa.21048}{doi:10.1002/rsa.21048}.
\bibitem{CRV09} G.~Cardona, F.~Rossell\'o and G.~Valiente. Comparison of tree-child phylogenetic networks.
\emph{IEEE/ACM Trans.\ Comput.\ Biol.\ Bioinform.} 6(4):552--569, 2009. \href{https://doi.org/10.1109/TCBB.2007.70270}{doi:10.1109/TCBB.2007.70270}.
\bibitem{Greenhill00} C.~Greenhill. The complexity of counting colourings and independent sets in sparse graphs and
hypergraphs. \emph{Comput.\ Complexity} 9(1):52--72, 2000. \href{https://doi.org/10.1007/PL00001601}{doi:10.1007/PL00001601}.
\bibitem{ISS10} L.~van Iersel, C.~Semple and M.~Steel. Locating a tree in a phylogenetic network.
\emph{Inform.\ Process.\ Lett.} 110(23):1037--1043, 2010. \href{https://doi.org/10.1016/j.ipl.2010.07.027}{doi:10.1016/j.ipl.2010.07.027}.
\bibitem{LSS13} S.~Linz, K.~St~John and C.~Semple. Counting trees in a phylogenetic network is \#P-complete.
\emph{SIAM J.\ Comput.} 42(4):1768--1776, 2013. \href{https://doi.org/10.1137/12089394X}{doi:10.1137/12089394X}.
\bibitem{MS26} Y.~Murakami and C.~Semple. Note on the maximum number of trees displayed by a tree-child network.
\href{https://arxiv.org/abs/2606.14464}{arXiv:2606.14464}, 2026.
\bibitem{PB83} J.~S.~Provan and M.~O.~Ball. The complexity of counting cuts and of computing the probability that a
graph is connected. \emph{SIAM J.\ Comput.} 12(4):777--788, 1983. \href{https://doi.org/10.1137/0212053}{doi:10.1137/0212053}.
\bibitem{SW26} C.~Semple and K.~Wicke. A sharp lower bound for the number of phylogenetic trees displayed by a
tree-child network. \emph{Ann.\ Comb.}, 2026 (online 13 May 2026). \href{https://doi.org/10.1007/s00026-026-00825-x}{doi:10.1007/s00026-026-00825-x}.
\href{https://arxiv.org/abs/2508.13414}{arXiv:2508.13414}.
\bibitem{Steel16} M.~Steel. \emph{Phylogeny: Discrete and Random Processes in Evolution}. CBMS-NSF Regional Conf.\
Ser.\ Appl.\ Math.\ 89, SIAM, 2016.
\bibitem{Valiant79} L.~G.~Valiant. The complexity of enumeration and reliability problems. \emph{SIAM J.\ Comput.}
8(3):410--421, 1979. \href{https://doi.org/10.1137/0208032}{doi:10.1137/0208032}.
\bibitem{Willson10} S.~J.~Willson. Properties of normal phylogenetic networks. \emph{Bull.\ Math.\ Biol.}
72(2):340--358, 2010. \href{https://doi.org/10.1007/s11538-009-9449-z}{doi:10.1007/s11538-009-9449-z}.
\bibitem{Willson12} S.~J.~Willson. Tree-average distances on certain phylogenetic networks have their weights
uniquely determined. \emph{Algorithms Mol.\ Biol.} 7:13, 2012. \href{https://doi.org/10.1186/1748-7188-7-13}{doi:10.1186/1748-7188-7-13}.
\end{thebibliography}
\end{document}